\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Nikita Lebedev},pdftitle={The two Sunada pairs of genus-three hyperbolic surfaces}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\ii}{\mathrm i}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\begin{document}
\title{The two Sunada pairs of genus-three hyperbolic surfaces}
\author{Nikita Lebedev}
\date{January 1, 2027}
\maketitle

\begin{abstract}
Two nonisometric closed orientable hyperbolic surfaces can have
the same Laplace spectrum. We prove that, up to isometry,
Sunada's construction yields exactly two such pairs in genus
three and none in genus two. The genus-three result answers a
question of Josefsson, whose example consists of 48-sheeted
covers of the $(2,4,6)$ triangle orbifold. We construct the
second pair as 80-sheeted covers of the $(2,4,5)$ triangle
orbifold. To prove completeness, we compare an enumeration of
covers with an independent character count. Each pair exhausts
its isospectral class among all closed Riemannian manifolds.
Among closed orientable hyperbolic surfaces of genus three, a
finite initial segment of the set of closed geodesic lengths
already identifies the pair, even without multiplicities.
\end{abstract}

\section{The classification}

Nonisometric closed orientable hyperbolic surfaces with the same
Laplace spectrum have long been known in every genus at least
four \cite{Buser,LL,LV}. Using Sunada's construction \cite{Sun},
Josefsson \cite[Theorem~1.2]{Josefsson} recently found such a
pair in genus three, leaving only genus two open. We answer
Josefsson's Problem~7.3 by classifying all genus-three pairs
obtained by this method.

A \emph{Sunada pair} consists of two connected surfaces
$K_1\backslash M,K_2\backslash M$, where a finite group $Q$
acts isometrically on a closed Riemannian manifold $M$,
the subgroups $K_1,K_2$ act freely, and their permutation
representations on $Q/K_i$ have equal characters. Equivalently, the subgroups meet each conjugacy class of $Q$ in
the same number of elements. Other elements of $Q$ may have fixed
points. We consider unordered pairs up to isometry, without
markings or a choice of orientation. We normalize hyperbolic
metrics to have curvature $-1$.

\begin{theorem}\label{t:main}
In genus two every Sunada pair of closed orientable hyperbolic
surfaces is isometric. In genus three the complete list of
nonisometric Sunada pairs is given in Table~\ref{tab:result}.
\end{theorem}

\begin{table}[h]
\centering
\begin{tabular}{cccc}
Triangle type & Degree & Systole & Additional length\\[2pt]\hline
$(2,4,6)$ & $48$ & $2\arcosh\sqrt3$ & $2\arcosh 4$\\
$(2,4,5)$ & $80$ & $2\arcosh\varphi$ & $2\arcosh\varphi^3$
\end{tabular}
\caption{The pairs, with $\varphi=(1+\sqrt5)/2$. In each row,
only one member has two perpendicular closed geodesics with
the indicated lengths, even allowing repetitions.}
\label{tab:result}
\end{table}

Josefsson's pair appears in the first row. The new pair in the
second row has a shorter systole. For each row we give explicit
permutation actions and distinguish the two surfaces by the way
their short geodesics meet. Both base orbifolds are rigid.
Each of the four surfaces admits an orientation-reversing
isometry, since its action is isomorphic to its mirror
(Section~\ref{s:tables}).
\begin{corollary}
The locus of surfaces of genus three having a nonisometric
Sunada partner has four points in moduli space. In particular
Sunada's construction cannot give the positive dimension
asked about in \cite[Problem~7.2]{Josefsson}.
\end{corollary}
Whether such a family exists in genus three remains open, as does
Buser's conjecture that the spectrum determines every closed
orientable hyperbolic surface of genus two \cite[p.~332]{Buser}.
The examples of Barden and Kang \cite{BK} illustrate why the
constant-curvature hypothesis matters.

After constructing the two pairs, we prove that the list is
complete. The main difficulty is to account for orbifolds that
vary in families, symmetries that reverse orientation, and
distinct coverings that yield the same unmarked surface. Finally,
we show that neither pair admits a third isospectral partner,
even among all closed Riemannian manifolds
(Theorem~\ref{t:partners}).

\section{The two pairs}\label{s:pairs}

Let
\[
 \Delta_k=\langle x,y:x^2=y^4=(xy)^k=1\rangle
                 \quad(k=5,6)
\]
be the orientation-preserving triangle group with angles
$\pi/2,\pi/4,\pi/k$. We use
permutations acting on the left, with products applied
rightmost first. Put $n=80$ for $k=5$ and $n=48$ for $k=6$.
Label the sheets from zero through $n-1$. Take
\[
                   y=\prod_{j=0}^{n/4-1}
                       (4j,\;4j+1,\;4j+2,\;4j+3).
\]
We give the two choices of $x$ as products of transpositions.

For $k=6$, action $A$ is given by
\[\begin{gathered}
(0\,4)(1\,8)(2\,44)(3\,29)(5\,9)(6\,12)(7\,17)(10\,20)\\
(11\,27)(13\,16)(14\,46)(15\,41)(18\,32)(19\,39)(21\,24)(22\,43)\\
(23\,38)(25\,28)(26\,35)(30\,45)(31\,34)(33\,36)(37\,40)(42\,47)
\end{gathered}\]
For $k=6$, action $B$ is given by
\[\begin{gathered}
(0\,4)(1\,8)(2\,38)(3\,29)(5\,9)(6\,12)(7\,17)(10\,20)\\
(11\,45)(13\,16)(14\,46)(15\,41)(18\,32)(19\,27)(21\,24)(22\,31)\\
(23\,44)(25\,28)(26\,35)(30\,39)(33\,36)(34\,43)(37\,40)(42\,47)
\end{gathered}\]
For $k=5$, action $A$ is given by
\[\begin{gathered}
(0\,4)(1\,8)(2\,6)(3\,24)(5\,28)(7\,17)(9\,12)(10\,40)\\
(11\,21)(13\,16)(14\,52)(15\,46)(18\,20)(19\,58)(22\,44)(23\,64)\\
(25\,32)(26\,42)(27\,37)(29\,36)(30\,76)(31\,33)(34\,66)(35\,73)\\
(38\,75)(39\,54)(41\,51)(43\,49)(45\,48)(47\,56)(50\,72)(53\,63)\\
(55\,61)(57\,60)(59\,69)(62\,77)(65\,68)(67\,70)(71\,79)(74\,78)
\end{gathered}\]
For $k=5$, action $B$ is given by
\[\begin{gathered}
(0\,4)(1\,8)(2\,6)(3\,24)(5\,28)(7\,17)(9\,12)(10\,40)\\
(11\,21)(13\,16)(14\,52)(15\,46)(18\,20)(19\,64)(22\,44)(23\,54)\\
(25\,32)(26\,63)(27\,37)(29\,36)(30\,50)(31\,33)(34\,76)(35\,73)\\
(38\,75)(39\,78)(41\,51)(42\,77)(43\,49)(45\,48)(47\,56)(53\,68)\\
(55\,61)(57\,60)(58\,72)(59\,62)(65\,71)(66\,74)(67\,69)(70\,79)
\end{gathered}\]

For $k=6$, our actions $A$ and $B$ correspond, in that order, to
the second and first actions in \cite[Table~1]{Josefsson}. To
compare them, we invert Josefsson's generators to convert his
right actions to left actions, then use the rooted codes of
Section~\ref{s:check} to identify the relabelings.

In each case one checks directly that the action is transitive
and every cycle of $xy$ has length $k$. The stabilizer of a sheet
is torsion-free because every elliptic element is conjugate to a
power of a vertex rotation and every nonidentity such power acts
without fixed points. The covers are therefore connected surfaces
of Euler characteristic $n(1/2+1/4+1/k-1)=-4$.

For actions $A,B$ of one group on finite sets write $o(A,B)$
for the number of orbits on their product under simultaneous
action. The two choices give
\[
 \begin{array}{c|ccc}
   k&o(A,A)&o(A,B)&o(B,B)\\ \hline
   5&18&18&18\\
   6&10&10&10 .
 \end{array}
\]
We compute these counts one orbit at a time, starting with an
unused pair of sheets and applying $x$ and $y$ simultaneously in
both coordinates. By orbit counting, the three entries in each
row are the inner products of the permutation characters in the
common finite image. Their equality shows that the difference of
the characters has squared norm zero. Taking the common kernel as
the covering subgroup, we obtain isospectrality by Sunada's
theorem.

\subsection{An intrinsic distinction}

In $\SL_2(\RR)$ choose lifts $X,Y$ of $x,y$ with
\[
 X=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}s&t+v\\v-t&s\end{pmatrix},\qquad
 s=\cos(\pi/4),\quad t=\cos(\pi/k),\quad v=\sqrt{s^2+t^2-1}.
\]
Thus $\tr X=0$, $\tr Y=\sqrt2$, $\tr(XY)=-\alpha$ for
$\alpha=2t$. The matrices represent rotations about the first two vertices.
The second vertex, fixed by $Y$, is $\ii(t+v)/\sin(\pi/4)$, and
the hyperbolic cosine of its distance from $\ii$ is
$t/\sin(\pi/4)$. The absolute trace determines the length and is
independent of the choice of lift. To distinguish the two
surfaces, we ask whether they contain a pair of closed geodesics
that meet at right angles and have absolute traces
\begin{equation}\label{e:two}
        (2\varphi,2\varphi^3) \quad(k=5),\qquad
        (2\sqrt3,8)\quad(k=6).
\end{equation}
For hyperbolic $G,H$ the exact right-angle test is
\begin{equation}\label{e:right}
                       2\tr(GH)=\tr G\,\tr H.
\end{equation}
Indeed, after diagonalizing $G$, this says the two diagonal
entries of $H$ agree. The hyperbolic fixed points of $H$
are then opposite real numbers, and conversely. The condition
is invariant under conjugation and choice of lifts.

\begin{lemma}\label{l:bound}
Let $T>2$. Every hyperbolic element of $\Delta_k$ with a fixed
sheet and absolute trace at most $T$ is conjugate in $\Delta_k$
to an element $G$ with
\begin{equation}\label{e:norm}
             (\tr G)^2+(\tr(XG))^2\le2T^2-4 .
\end{equation}
For right-angle pairs of such traces it suffices to check
two elements in this list having a common fixed sheet.
\end{lemma}
\begin{proof}
Choose a point on the axis, or the intersection of the two axes
for a pair. Move it by $\Delta_k$ into the two triangles sharing
the side between the first two vertices. This fundamental domain
lies within distance $R$ of the vertex $\ii$ of order two, where
\[
       \cosh R=\max\left(\frac{t}{\sin(\pi/4)},
                           \frac{s}{\sin(\pi/k)}\right)\le\sqrt2 .
\]
This follows from the cosine rule at the vertices and convexity
of balls. The conjugated elements fix a common sheet. Conversely,
any common fixed sheet suffices since the sheet stabilizers are
conjugate. For length $l$ and axis distance $r$ from $\ii$,
the displacement satisfies
\[
     2\cosh d(\ii,G\ii)=2+((\tr G)^2-4)\cosh^2 r .
\]
This follows at once in coordinates about the axis, with
$|\tr G|=2\cosh(l/2)$. The left side is the sum of the
four squared matrix entries, equal to the left side of
\eqref{e:norm} minus two. Thus the required bound is
$4+(T^2-4)\cdot 2=2T^2-4$.
\end{proof}

Starting at the identity, we multiply on the right by
$X,Y,Y^{-1}$ and retain each new projective matrix satisfying
\eqref{e:norm}. To see why the search reaches every matrix within
the bound, join the interiors of the initial and target
reflection chambers by a generic geodesic segment.
It crosses finitely many walls, each separating the initial
chamber from the one entered. At each step reflection in
the crossed wall moves the current image of the chosen
vertex weakly farther from the initial vertex, since both
are in the same closed half-plane before reflection.
The chamber sequence is given by successive right
multiplications by simple reflections. Write each prefix
as $g$ or $g s_0$, where $s_0$ reflects in the side through
the first two vertices and $g\in\Delta_k$. This does not
change the vertex image since $s_0$ fixes $\ii$.
The successive $g$'s differ on the right by the identity
or by one of $x,y,y^{-1}$: the simple reflections multiplied
by $s_0$ are the two corresponding rotations up to inversion
and the identity. This proves reachability inside the cutoff.
Finiteness follows by discreteness and compactness of the
point stabilizer in the isometry group.

\paragraph{Exact calculation.}
Since $v\ne0$, the displayed matrices give a basis $1,X,Y,XY$ of
the matrix algebra. To multiply on the right we need only the
relations
\[
             X^2=-1,\qquad Y^2=\sqrt2Y-1,\qquad
             YX=\sqrt2 X-\alpha-XY .
\]
The coefficients are in $\ZZ[\sqrt2,\alpha]$, where
$\alpha=\varphi$ or $\sqrt3$. Use the basis
$1,\alpha,\sqrt2,\sqrt2\alpha$ and compare signs by squaring
only when the two terms in a quadratic extension have opposite
signs. For coordinates $(a,b,c,d)$ of a matrix the two traces
in \eqref{e:norm} are $2a+\sqrt2c-\alpha d$ and
$-2b-\alpha c-\sqrt2d$.

For $T=9$ the cutoff is $158$. The table counts elements, so a
geodesic can occur more than once. In each case \eqref{e:two}
lists the only absolute traces at most nine of nonidentity
elements fixing a sheet, in increasing order.
\[
\begin{array}{c|r|rr|r|rr}
 k&\text{list size}&\text{first}&\text{second}
   &\text{orthogonal}& \text{on } A &\text{on } B\\\hline
 5&1598&34&6&56&448&0\\
 6&958&36&16&64&0&256
\end{array}
\]
The orthogonal column counts pairs with one element of each trace
satisfying \eqref{e:right}. The last two columns sum the number
of common fixed sheets over these pairs for each action. For
example, when $k=5$ the words
$y^{-1}xy^2xy^{-1}$ and $(xy^2)^4$ fix sheet 1 of $A$
and meet the test. At $k=6$ the words
$y^{-1}xy^{-1}xyx$ and $xyxy^2xy^{-1}xy^2$ do so on sheet 12
of $B$. The complete exact check, including the zero columns,
is in the supplement. This proves the distinctions and the
systole assertions of Table~\ref{tab:result}.

Both geodesics in each witness are primitive. For $k=6$, even the
longer geodesic has length less than twice the systole. For
$k=5$, its length is exactly twice the systole because
$\varphi^3=2\varphi^2-1$. The only possible obstruction to
primitivity is therefore a double traversal. But $(xy^2)^2$ takes
sheet 1 to sheet 42. Indeed a hyperbolic
translation has a unique square root in $\PSL_2(\RR)$,
the translation on the same axis by half the signed
distance. Thus this root does not lie in the stabilizer,
and both witnesses are primitive. The exclusion on the
other surface allowed arbitrary iterates.

\subsection{A common six-point description}\label{s:six}

The two pairs share a topological description despite their
different covering degrees.

\begin{proposition}\label{p:hex}
In each row of Table~\ref{tab:result}, the two surfaces are
regular Klein four covers of the same sphere with six cone
points of order two. The points can be numbered from zero
to five so that meridians with the same image are paired by
\[
        A:\quad04,\ 12,\ 35,\qquad
        B:\quad05,\ 13,\ 24.
\]
The matchings form a single alternating hexagon.
The two surfaces have a common unramified cover of genus
nine with group $(\ZZ/2)^2$ over each.
\end{proposition}

\begin{proof}
Put $r=xy$ and $d=5,3$ for $k=5,6$ respectively.
Let $J$ be the kernel of the map to the dihedral group of order
$2d$ sending $x,y$ to reflections whose product has order $d$.
Then $J$ has signature $(0;2,2,2,2,2)$. Indeed the point of
order four gives $d$ involutions, and for $k=6$ the
last vertex gives two more. The area gives genus zero.

Take the following representatives of the five cone
classes:
\[
 a_j=r^{-j}y^2r^j\quad(0\le j<d),\qquad
             a_3=r^3,\ a_4=xr^3x\quad(k=6\text{ only}).
\]
The cosets in the dihedral quotient at the two vertices
give the indicated representatives. Their ordered product
is one, since $(y^2r^{-1})^d r^d=xr^dxr^d$.
They generate $J$. In fact the subgroup they generate
contains $r^d$ and is normalized by $r$. It is normalized
by $x$ as well, using $xrx=y^2r^{-1}$ and
$xy^2x=ry^2r^{-1}$. Here at $k=6$ the product
relation allows us to remove $a_4$, leaving just
the $r$-conjugates of $y^2$ and $r^3$. Killing $y^2,r^d$ gives exactly
the dihedral quotient.

Branch the double cover of this five-point sphere at
positions $(i,j)=(1,2)$ for $k=5$ and $(2,3)$ for $k=6$.
It is again a sphere, now with six order-two points.
Write the three remaining generators in increasing index
order as $g_0,g_1,g_2$. The kernel of the map to $\ZZ/2$
is generated by these and $g_{b+3}=a_i g_b a_i$ for
$0\le b\le2$. Indeed $a_j$ can be removed by the product
relation, and these generators then result from the two
coset representatives $1,a_i$.

For each action the indicated four sheets are preserved
by these six generators. On the ordered block denote the
three double transpositions by the numbers of the sheets
to which they send position zero, using positions
$0,1,2,3$ in the block. Direct substitution gives
\[
\begin{array}{cc|c|c}
 k&&\text{sheets}&g_0,\ldots,g_5\\\hline
 5&A&8,10,24,26&1,2,2,3,1,3\\
 5&B&16,18,44,46&1,2,3,2,3,1\\
 6&A&1,3,13,15&1,2,2,3,1,3\\
 6&B&0,2,21,23&1,3,2,3,2,1
\end{array}
\]
In each row the action is regular, and $4\cdot 2\cdot 2d$
is the full triangle index. Thus the kernel on this block
is the full stabilizer of a sheet. The table gives the
stated matchings. The two maps together surject onto
$(\ZZ/2)^4$: each nontrivial character of one copy of
the Klein four group is trivial on exactly one matched
pair of cone generators, and no edge is common.
The intersection is therefore of index four in either
surface group, giving genus $1+4(3-1)=9$.
\end{proof}

Thus varying the marked six-point sphere produces both pairs from
the same two topological covering maps. The monodromy groups are
abelian, so the images of the meridians determine the maps, and
every permutation of the three nonidentity elements is an
automorphism. The two distinct normal subgroups of the sphere
group cannot themselves be almost conjugate. Equality of
characters holds in the larger group. The full
permutation images of $\Delta_k$ have orders $5120$
and $3072$, respectively, by closing the two generators
under multiplication. Each pair has equal kernels since
the character detects which elements fix all sheets.
In both rows the covering surface
from the common kernel of the triangle actions has
genus $1+64(3-1)=129$.

\section{From a Sunada construction to a finite list of tests}

\subsection{The common orbifold}
Suppose a Sunada construction has connected orientable hyperbolic
quotients $S_i$ of genus $g=2$ or $3$. We first reduce to a connected common cover with an effective
group action. If the manifold is disconnected, each $K_i$ acts
transitively on its components. Both permutation actions remain
transitive when restricted to the stabilizer of a chosen
component, with point stabilizers given by its intersections with
the $K_i$. To pass to an effective action, take invariants under the kernel
of the action on the chosen component. The resulting modules are
the permutation modules on the sets of kernel orbits. Their
characters are still equal, and the quotient surfaces are
unchanged.

The common cover inherits the hyperbolic metric by local isometry.
Lift the finite group action to the hyperbolic plane. This gives
a cocompact discrete group $\Lambda\le\Isom(\HH^2)$ and
torsion-free subgroups $H_i$ corresponding to the two surfaces.
Both $H_i$ lie in $\Delta=\Lambda\cap\Isom^+(\HH^2)$ by
orientability. The two $\Lambda$-actions on $\Lambda/H_i$ have
equal characters. Put $n=[\Delta:H_i]$ and let $\chi_i$
be the character of $\Delta$ on $\Delta/H_i$. If
$\Delta=\Lambda$, compare $\chi_1,\chi_2$. Otherwise take the
induced orientation-reversing involution $\iota$ of the
orbifold $\Delta\backslash\HH^2$. Restricting the
$\Lambda$-actions to $\Delta$ gives
\begin{equation}\label{e:sum}
                \chi_1+\chi_1^\iota=\chi_2+\chi_2^\iota .
\end{equation}
Here a lift of $\iota$ acts by conjugation on $\Delta$.
Its square is inner, and the choice of lift does not affect
characters. Conversely, \eqref{e:sum} gives equality
of the induced characters, since both vanish outside the
normal subgroup $\Delta$ of index two. Conjugate $\Delta$-actions, including after this
twist, give isometric surfaces. Conjugacy of actions here
means a bijection intertwining every generator.

An additional symmetry of the orbifold allows us to pass to a
finite-index overgroup of $\Lambda$. By transitivity of
induction, the permutation characters remain equal. Equivalently,
we can work in the common finite quotient by the normal core of
$H_1\cap H_2$ in the larger group. When $\iota$ occurs in
\eqref{e:sum}, we can quotient the orientable base by any
holomorphic orbifold involution commuting with $\iota$, since
$\iota$ then descends to the quotient. The lifts act by
isometries because conformal and anticonformal automorphisms
preserving cone orders also preserve the uniformizing metric.

\subsection{Signatures}
Write $(h;s_1,\ldots,s_e)$ for the genus and cone orders of the
orientable base. The two covers give transitive permutation
actions of its group of degree $n$. Each cone generator of
order $s$ has all cycles of size $s$, since no conjugate of
a nontrivial power may lie in a sheet stabilizer. By orbifold
Euler characteristic,
\begin{equation}\label{e:Euler}
 s_i\mid n,\qquad
 n(2h-2)+\sum_i(n-n/s_i)=2g-2 .
\end{equation}
We may assume $n\ge2$. The upper bound $n\le84(g-1)$ follows from
\eqref{e:Euler}, since the least positive value of
$2h-2+\sum_i(1-1/s_i)$ is $1/42$, attained at $(2,3,7)$.

In degrees two and three, even the weaker equality \eqref{e:sum}
forces isometry. An element in the kernel of the first action
must lie in the kernel of the second action or of its twist.
Otherwise the right side is at most $2(n-2)<n$. Since a group
cannot be the union of two proper subgroups, one of these kernels
contains the entire first kernel. The containment must be
equality. In degree two the transitive image is unique, and in
degree three the only possibilities are the cyclic group of order
three and $S_3$, neither a proper quotient of the other. Equal
kernels give equivalent actions because the point stabilizers in
the faithful images are conjugate. The same argument
works for four sheets on a sphere with all cone orders two.
Every fixed-point-free involution on four letters belongs to
the group of order four of double transpositions, so a transitive
image is regular with character zero away from its kernel.

We use the following symmetries to reduce the remaining
signatures.
\begin{itemize}
\item A sphere with cone orders $(a,a,b)$ has a holomorphic
involution interchanging the first two points, giving signature
$(2,a,2b)$ on the quotient. For distinct $a,b$ it commutes
with any antiholomorphic involution. For three equal orders
choose a transposition commuting with the induced permutation,
which has order dividing two. Repeat to reach three distinct
orders. Commutation can be checked on the three points,
since the conjugate of the holomorphic symmetry remains
holomorphic. The process terminates since each step
doubles the covering degree, which is bounded above.
\item For a sphere with $(a,a,b,b)$, a holomorphic involution
interchanges both pairs, by the double-transposition symmetries
of the cross ratio. The quotient has $(2,2,a,b)$. With
$a\ne b$ this involution commutes with any $\iota$ as above,
since the holomorphic maps are determined by their
permutations of the four points. For four equal orders
choose one of the three double transpositions fixed by the
conjugation action of $\iota$. It exists because that action
has order dividing two. Apply the reduction again if necessary.
\item On a torus with one cone point of order $a$, negate
about that point to obtain $(2,2,2,2a)$ on a sphere. For
two order-two points $p,q$, use $z\mapsto p+q-z$ to obtain
$(2,2,2,2,2)$. These involutions commute with the possible
$\iota$, since antiholomorphic maps of complex tori are affine.
\end{itemize}
None of these reductions requires $\iota$ to have a fixed point.
We will need a fixed circle only in the next step. Applying the
reductions to \eqref{e:Euler} leaves the following sphere
signatures, with the triangle cases listed individually in
Section~\ref{s:tables}.
\[
\begin{array}{c|l|l}
 g & (s_i)& n\\\hline
 2&\text{triangles}&\text{Table~\ref{tab:two}}\\
 2&(2,2,2,k),\quad k=3,4,6 &12,8,6\\
 3&\text{distinct triangles}&\text{Table~\ref{tab:three}}\\
 3&(2,2,2,k),\quad k=3,4,6,10 &24,16,12,10\\
 3&(2,3,3,6),\ (2,2,2,2,2),\ (2,2,2,2,3),\ (2,2,2,4,4)&6,8,6,4
\end{array}
\]
To reproduce the list, let $0\le h\le g$ and $2\le n\le84(g-1)$.
For each choice, enumerate nondecreasing lists of $e$ divisors of
$n$ greater than one with $ne\le4g-4-2n(2h-2)$, retaining those
that satisfy \eqref{e:Euler}. The reduction to distinct cone
orders suffices for the triangle cases. As a check in genus two
we also test triangles with repeated orders, using the reflection
fixing all three points.

\subsection{Reflections and marking}\label{s:mirror}
A sphere group has a presentation by cone generators
$g_1,\ldots,g_e$, with the specified orders and product one.
For a distinct-order triangle the reflection fixing the
three cone points is always an isometry. Thus in this case
we may test just \eqref{e:sum}, even when the given group
preserves orientation. On the first two generators the reflection
amounts to replacing each by its inverse up to simultaneous
conjugation.

For each remaining nontriangle signature we first compare the
ordinary characters. To test \eqref{e:sum}, observe that some
cone order occurs an odd number of times. An
orientation-reversing involution must therefore fix a cone point,
so in conformal coordinates it is reflection in a circle. We
enumerate, for each order, the possible numbers of pairs
exchanged by the reflection and all cyclic orderings of the fixed
cone points by order.

To describe the twist on generators, list the exchanged pairs as
two-letter blocks, followed by the fixed letters in cyclic order.
For each block let $P$ be the product of the letters preceding
it. Replace the
block $(g_1,\ldots,g_j)$, indexed here just within the block,
by
\begin{equation}\label{e:mirror}
        (P g_j^{-1}P^{-1},\ldots,P g_1^{-1}P^{-1})
                          \qquad(j=1,2) .
\end{equation}
Indeed choose a regular point on the fixed circle as infinity,
with reflection given by complex conjugation. By an equivariant
homeomorphism put the paired points in successive small
symmetric disks centered on the real line before the remaining
real cone points. This is possible by moving one member of
each pair in the upper half-plane, reflecting in the lower
half-plane. Use a real base point to the left and positive
meridians whose access paths pass above the preceding disks.
The lower reflected path differs by the positive meridians
around those disks, in order, giving the conjugation by $P$.
Within a disk the two meridians are exchanged and inverted,
using reflected access arcs, or the single meridian is inverted.
The product for the block is its positive outer boundary
meridian, with the lower point taken first in a two-point
disk. Here based loops are concatenated from left to right
in the product, independently of our convention for the
left action of the presented group. This gives \eqref{e:mirror}. In particular every prefix
ending at a block boundary goes to its inverse.
Reordering a list of cone orders for enumeration uses the
invertible move $(a,b)\mapsto (b,b^{-1}ab)$, preserving the
product and all action comparisons.

\section{Certificates of exhaustiveness}\label{s:check}

To prove completeness, we need to certify the lists of covers
independently of the search. For each signature we check that the
listed actions are valid, transitive and pairwise inequivalent. A
character calculation gives the total weight, or mass, of all
such actions. Since every action contributes a positive weight,
equality of the two totals rules out omissions. We then compare
the characters required by the geometry.

\subsection{Based codes}
Once we have checked the cycle lengths and the product relation,
we choose a root and label it zero. We scan the labeled sheets in
order, recording their images under the generators in a fixed
order and assigning each new sheet the next unused label. The
resulting string is the rooted code. Transitivity amounts to
reaching all $n$ sheets.

Two rooted codes agree exactly when an equivariant bijection
sends one root to the other, since the root determines the map on
its entire orbit. The least code over all roots therefore
determines the unrooted action. Its multiplicity is the order of
the equivariant automorphism group, since only the identity fixes
a root. We check that the least codes are distinct. For
triangles, two generators suffice, and we store only the first
permutation because the second has consecutive cycles of the
prescribed length.

\subsection{Mass}
For a sphere signature $\mathbf s=(s_1,\ldots,s_e)$ let
$M_n$ be the number of tuples on $n$ named letters with the
indicated cycle types and product one, divided by $n!$.
This count includes intransitive tuples. We set $M_n=0$ if any
cone order fails to divide $n$. For $k\mid n$ let
\[
      z_k=k^{n/k}(n/k)!,\qquad
      D_k(\lambda)=
          \frac{\chi^\lambda(k^{n/k})}{z_k},
\]
where $\lambda\vdash n$ indexes an irreducible character
of the symmetric group, and $k^{n/k}$ denotes the cycle type.
Then
\begin{equation}\label{e:mass}
        M_n=\sum_{\lambda\vdash n}
                   \frac{\prod_{i=1}^e D_{s_i}(\lambda)}
                             {D_1(\lambda)^{e-2}}.
\end{equation}
The class sum of cycle type $k^{n/k}$ acts on the irreducible
representation indexed by $\lambda$ as the scalar $D_k/D_1$. The
trace of the product of the class sums in the regular
representation is $n!$ times the number of tuples. Decomposing
this trace with weights equal to the squared dimensions gives
\eqref{e:mass}. Since the class-sum eigenvalues are rational
algebraic integers, multiplying each summand by $(n!)^2$ gives an
integer.

A transitive action contributes $1/|\Aut|$ to the mass.
Each orbit defines a torsion-free orientable surface cover
because all cycles of each generator have the prescribed length.
Every orbit therefore contributes a negative even Euler
characteristic. In genus two there can be only one orbit. In
genus three the only alternative to transitivity is a pair of
genus-two orbits, each of size $n/2$. Hence the transitive mass
is
\begin{equation}\label{e:subtract}
       M_n^{\rm tr}=M_n\ \ (g=2),\qquad
       M_n^{\rm tr}=M_n-\tfrac12 M_{n/2}^2\ \ (g=3),
\end{equation}
taking the subtracted term to be zero when $n$ is odd.
The factor $1/2$ forgets the order of the two labeled
blocks. We verify the mass by summing the reciprocals of the automorphism
group orders of the listed actions. Equivalently, the number of
rooted actions must equal $n M_n^{\rm tr}$.

\subsection{Evaluating the mass}
The two implementations use the usual Frobenius characteristic
map, Jacobi--Trudi and Giambelli identities \cite[Chapter~I]{Mac}.
Setting $p_k=1$ and all other power sums to zero sends
$s_\lambda$ to $D_k(\lambda)$ and the complete symmetric function
of degree $m$ to
\[
       h_m=
       \begin{cases}
          1/(k^j j!),&m=kj,\ j\ge0,\\
          0,&\text{otherwise}.
       \end{cases}
\]
For the smaller cases we use the determinant of
$h_{\lambda_i-i+j}$ padded to $n$ rows. With $b_i=\lambda_i+n-i$
and $c_j=n-j$, we sort the rows and columns by the residues of
$b_i,c_j$ modulo $k$ in the same order. The determinant vanishes
unless the counts match. After extracting the power $k^{-n/k}$, each
block has entries $1/(u-v)!$ with the row quotients $u$
in decreasing order and the column quotients $v$ descending
from $n/k-1$ to zero. Negative factorial arguments give
zero entries. Its determinant is
$\prod_{i<j}(u_i-u_j)/\prod_i u_i!$ by falling factorials.
We retain the signs of both sorting permutations. For the largest order $k$ we generate only partitions passing
this test. Within each residue class we add the rows of a
partition to the list of quotients from $n/k-1$ down to zero. The
$k$ partitions have total size $n/k$. Reassembling and sorting
the $b_i$ gives exactly the required partitions of $n$.

For genus-three triangles the larger implementation uses
Frobenius arm and leg coordinates $(a_i\mid b_i)_{i=1}^l$
instead. Both lists are strictly decreasing and their
weight is $\sum_i(a_i+b_i+1)=n$. By Giambelli, $D_k$ is
the determinant with $(i,j)$ entry
\begin{equation}\label{e:hook}
   \frac{(-1)^{b_j-\lfloor b_j/k\rfloor}
           \mathbf1_{k\mid a_i+b_j+1}}
        {(a_i+b_j+1)\,F_k(a_i)F_k(b_j)},\qquad
             F_k(m)=k^{\lfloor m/k\rfloor}\lfloor m/k\rfloor ! .
\end{equation}
For the hook of size $kh$ this follows, for example, from
the exterior powers of the standard representation. Its
character at $k^h$ is the coefficient of $z^{b_j}$ in
$(1-(-z)^k)^h/(1+z)$, namely
$(-1)^{b_j-\lfloor b_j/k\rfloor}\binom{h-1}{\lfloor b_j/k\rfloor}$.
Dividing by $k^h h!$ gives the stated entry.

Group rows by $a_i\bmod k$ and columns by $(-1-b_j)\bmod k$,
each in increasing residue order with values decreasing
within groups. Equal counts are necessary and sufficient
for a nonzero determinant, since each resulting block
after extracting the signed row and column factors is
Cauchy. For the largest order $r$ enumerate $r$ partitions
of total size $n/r$ as above. For the partition of residue
$j$ replace each of its arm coordinates $a$ by $ra+j$
and each leg $b$ by $rb+(r-1-j)$. This is a bijection
onto the balanced arm and leg lists, by division with
remainder. Test the two other balances by splitting the
residues into two groups and matching opposite count
differences. The omitted last difference for each modulus
is forced by the total counts.

When the residue counts match, the Cauchy determinant formula
shows that the absolute value of the determinant in
\eqref{e:hook} is the reciprocal of the product of all hook
lengths divisible by $k$ (see also \cite{FL}). The multiset of hook lengths
in Frobenius coordinates is
\begin{equation}\label{e:multiset}
 \begin{split}
   &\bigsqcup_i\big([1,a_i]\sqcup[1,b_i]\big)
                 \ \sqcup\ \{a_i+b_j+1:i,j\}\\
   &\hspace{15mm}\text{with }\quad
             \{a_i-a_j,b_i-b_j:i<j\}\quad\text{removed}.
 \end{split}
\end{equation}
Indeed the upper left square gives the cross terms. In
the arm of row $i$ beyond that square the missing lengths
in $[1,a_i]$ are exactly the differences with rows $j>i$,
as seen by moving along the rim, and similarly for legs.
Equivalently, the product rule for multiples of $k$
can be read directly from \eqref{e:hook}: the Cauchy
denominator gives exactly the cross terms divisible by $k$,
the numerator removes precisely the divisible differences,
and $F_k$ supplies the two initial intervals.

Thus a hook length $h$ in a triangle summand occurs with
exponent $1-\#\{i:s_i\mid h\}$. Retain the row and column
sorting signs for all four determinants and the column
signs of \eqref{e:hook}. The input arm and leg lists
can be left unsorted if the same order is used for all
four determinants: a common row or column transposition
changes all four signs, leaving their product unchanged.
The denominator divides $(n!)^2$
even before cancellation against numerator factors, since
each negative exponent has absolute value at most two
and the total hook product divides $n!$. The program uses
this common denominator and exact integer arithmetic.
Transposing a diagram leaves its contribution unchanged:
the character twist is the sign, and the product of the
cycle signs is one by \eqref{e:Euler}. We may therefore
double one side when the largest arm and leg differ.

\subsection{Character comparisons}

For the ordinary test, the squared norm of the difference between
the two characters is
\[
                      o(A,A)+o(B,B)-2o(A,B).
\]
For the reflection test replace $o(A,B)$ throughout by
$o(A,B)+o(A,B^\iota)$. Since the twist preserves inner products and its square is inner,
this gives half the squared norm of the difference between the
two sides of \eqref{e:sum}. We count orbits using the generator
permutations. An action and its own reflection give isometric
surfaces, so we omit that comparison.

We can often rule out a pair before computing any orbits. A
single word with different fixed-point counts rules out equality
of characters, with the reflected counts added when appropriate.
Cycle types serve the same purpose, since divisor inversion
recovers them from fixed-point counts of powers. We can therefore
use a short list of words and reduce the resulting data to a
modular key. Different keys rule out equality, and we test every
surviving pair by exact orbit counts.

\section{Results of the comparison}\label{s:tables}

Tables~\ref{tab:two}--\ref{tab:three} list the results. Columns
$A$ and $R$ give the numbers of inequivalent transitive actions
and rooted actions, respectively. For triangles in genus three,
$U$ counts actions up to reflection. The nontriangle tests yield
no pairs beyond equivalence or reflection. Nor do the genus-two
triangle tests, even when we use the summed characters for the
reflection fixing all three branch points.

\begin{table}[ht]
\centering\small
\begin{tabular}{rcrr@{\qquad}rcrr}
$n$ & $(p,q,r)$ & $A$ & $R$ & $n$ & $(p,q,r)$ & $A$ & $R$\\\hline
5 & $(5,5,5)$ & 4 & 8 & 16 & $(2,4,8)$ & 19 & 115\\
6 & $(3,6,6)$ & 4 & 12 & 18 & $(2,3,18)$ & 9 & 105\\
8 & $(2,8,8)$ & 4 & 21 & 20 & $(2,5,5)$ & 21 & 250\\
8 & $(4,4,4)$ & 6 & 29 & 24 & $(2,3,12)$ & 25 & 267\\
9 & $(3,3,9)$ & 4 & 24 & 24 & $(2,4,6)$ & 40 & 339\\
10 & $(2,5,10)$ & 7 & 33 & 24 & $(3,3,4)$ & 28 & 429\\
12 & $(2,4,12)$ & 6 & 45 & 30 & $(2,3,10)$ & 20 & 333\\
12 & $(2,6,6)$ & 13 & 66 & 36 & $(2,3,9)$ & 37 & 654\\
12 & $(3,3,6)$ & 8 & 60 & 40 & $(2,4,5)$ & 75 & 1100\\
12 & $(3,4,4)$ & 10 & 69 & 48 & $(2,3,8)$ & 77 & 1431\\
15 & $(3,3,5)$ & 9 & 93 & 84 & $(2,3,7)$ & 155 & 5376\\
\end{tabular}
\caption{Triangle actions in genus two.}
\label{tab:two}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{rrcrr}
$g$&$n$&Cone orders&$A$&$R$\\\hline
3 & 4 & $(2,2,2,4,4)$ & 7 & 13\\
3 & 6 & $(2,2,2,2,3)$ & 42 & 108\\
2 & 6 & $(2,2,2,6)$ & 3 & 9\\
3 & 6 & $(2,3,3,6)$ & 14 & 68\\
3 & 8 & $(2,2,2,2,2)$ & 200 & 480\\
2 & 8 & $(2,2,2,4)$ & 19 & 43\\
3 & 10 & $(2,2,2,10)$ & 74 & 450\\
2 & 12 & $(2,2,2,3)$ & 39 & 138\\
3 & 12 & $(2,2,2,6)$ & 279 & 1458\\
3 & 16 & $(2,2,2,4)$ & 786 & 4986\\
3 & 24 & $(2,2,2,3)$ & 2631 & 27828\\
\end{tabular}
\caption{Nontriangle tests. Among these bases, $(2,2,2,3)$
in genus three has the most actions.}
\label{tab:non}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{rcrrrr}
$n$&$(p,q,r)$&$A$&$U$&$R$&Pairs\\\hline
12 & $(3,4,12)$ & 110 & 69 & 1220 & 0\\
14 & $(2,7,14)$ & 183 & 112 & 2385 & 0\\
18 & $(2,6,9)$ & 335 & 202 & 5270 & 0\\
20 & $(2,4,20)$ & 510 & 297 & 9450 & 0\\
20 & $(2,5,10)$ & 533 & 309 & 9330 & 0\\
24 & $(2,4,12)$ & 997 & 603 & 18882 & 0\\
30 & $(2,3,30)$ & 1726 & 927 & 50050 & 0\\
30 & $(2,5,6)$ & 1349 & 724 & 36320 & 0\\
32 & $(2,4,8)$ & 2219 & 1316 & 54794 & 0\\
36 & $(2,3,18)$ & 3062 & 1630 & 99990 & 0\\
42 & $(2,3,14)$ & 3968 & 2080 & 156742 & 0\\
48 & $(2,3,12)$ & 6422 & 3437 & 276666 & 0\\
48 & $(2,4,6)$ & 7628 & 4239 & 260790 & 1\\
60 & $(2,3,10)$ & 12002 & 6239 & 644860 & 0\\
72 & $(2,3,9)$ & 19170 & 9869 & 1265256 & 0\\
80 & $(2,4,5)$ & 30756 & 15935 & 1856040 & 1\\
96 & $(2,3,8)$ & 47951 & 24793 & 3942994 & 0\\
168 & $(2,3,7)$ & 236334 & 119279 & 35065980 & 0\\
\end{tabular}
\caption{Triangle quotients in genus three with distinct cone orders. The
last column counts unordered pairs of distinct classes up to
reflection with equal summed characters.}
\label{tab:three}
\end{table}

For the $24$-sheeted covers of $(2,2,2,3)$, the total mass is
$9805/8$. Subtracting the disconnected contribution of $529/8$
and multiplying by $24$ gives $27\,828$ rootings.

For the $168$-sheeted covers of $(2,3,7)$ the corresponding
masses are $2950837/14$ and $64^2/2$, giving $35\,065\,980$
rootings. In this case \eqref{e:hook} involves $342\,158\,466$
balanced diagrams before we use transposition symmetry.

\paragraph{Completion of the proof.}
In each of the two surviving pairs in Table~\ref{tab:three}, both
actions are isomorphic to their own mirrors. Equality of the
summed characters therefore implies equality of the ordinary
characters. The rooted codes identify the four actions with those
of Section~\ref{s:pairs} up to relabeling. The right-angle test
distinguishes the two surfaces in each pair, and the systoles
distinguish the pairs. This proves Theorem~\ref{t:main}.\hfill$\square$

\section{No third member}\label{s:partners}

We now drop the requirement that a partner come from
Sunada's method. For a surface $S$ let $\mathcal T(S)$ be
the set of absolute traces $2\cosh(l/2)$ of its closed
geodesics, including iterates and ignoring multiplicity.
Write $S_0$ for either surface in row $k$ of
Table~\ref{tab:result}, with systole $s_0$.

\begin{theorem}\label{t:partners}
Let $S$ be any closed orientable hyperbolic surface of
genus three. Equality of its length set with that of $S_0$
below length $24s_0$ for $k=5$, or $20s_0$ for $k=6$,
implies that $S$ is isometric to a member of the same row.
For genus-three covers of the indicated triangle, put
\[
               c=4+6\varphi\quad(k=5),\qquad
               c=12\quad(k=6).
\]
Agreement of the absolute trace sets on $(2,c]$ suffices for
the same conclusion. Agreement on $(2,c)$ does not.
In particular the isospectral class of each row consists
of exactly two isometry classes among all closed Riemannian
manifolds.
\end{theorem}

A closed Riemannian manifold isospectral to $S_0$ is connected
because zero is a simple eigenvalue. By Weyl's law it is a
surface of the same area as $S_0$. For Gaussian curvature $K_0$,
the first three coefficients of the heat trace multiplied by
$4\pi t$ are
\[
       \operatorname{area},\qquad
       \tfrac13\int K_0,\qquad \tfrac1{15}\int K_0^2
\]
by \cite[(4.26)--(4.28)]{Heat}. Comparison with $S_0$ gives
$\int(K_0+1)^2=0$, so the surface is hyperbolic. Its spectrum
determines the number of closed geodesics of each length and
orientation type \cite{DR}. Since $S_0$ has no
orientation-reversing closed geodesics, neither does this
surface. It is therefore orientable, and its area gives genus
three. The first assertion now applies because the full length
sets agree.

For related results in the arithmetic setting, see Reid
\cite{Reid} and the effective comparison in
\cite[Theorem~1.1]{LMPT}. Here we use only finitely many lengths
and make no arithmetic assumption on the comparison surface.

\subsection{Recovering the ambient triangle}

Let $K=\QQ(\sqrt5)$ for $k=5$ and $K=\QQ$ for $k=6$. Write $Z$
for the square of the trace after normalizing the determinant to
one. Every element of $\Delta_k$ has $Z\in\mathcal O_K$. Indeed,
the matrix identities in Section~\ref{s:pairs} express its trace
as a polynomial with integer coefficients in $\tr X,\tr
Y,\tr(XY)$. Negating both generators accounts
for changing the sign of $\sqrt2$ and, for $k=6$, negating
$X$ alone accounts for changing the sign of $\sqrt3$.
Each word trace therefore belongs to a simultaneous eigenspace of
these sign changes. For $k=5$ it lies in $K$ or $\sqrt2 K$, and
for $k=6$ it lies in $\sqrt b\,\QQ$ for some $b\mid6$. Thus the
square class of a nonzero $Z$ is supported at $(2)$ for $k=5$,
and at two and three for $k=6$.
At the other real embedding for $k=5$, the displayed
matrices can be taken in $\mathrm{SU}(2)$ since $v$
becomes purely imaginary. For a hyperbolic element the
conjugate of $Z$ is then strictly between zero and four.

\paragraph{How much multiplication is visible.}
Suppose the length sets agree up to the strict bound in
Theorem~\ref{t:partners}. Then $S$ has systole $s_0$. Let $q=6$
for $k=5$ and $q=5$ for $k=6$. We first show that the diameter
$D_0$ of $S$ is less than $qs_0$. In fact a
minimizing segment of length $qs_0$ would give $q+1$
disjoint open embedded disks of radius $s_0/2$.
The area $8\pi$ allows at most
$\lfloor4/(\cosh(s_0/2)-1)\rfloor=q$ of them.

Take a base point on a systole and a lift $o$. The group
$\Gamma$ of $S$ is generated by side pairings of the
Dirichlet cell about $o$. Each moves $o$ by at most $2D_0$,
since its bisector meets the closed cell of radius at most
$D_0$. Include a systolic element $A$ moving $o$ by
$s_0$. We may also include a noncommuting $B$
moving $o$ by less than $4s_0$. Indeed the centralizer
of $A$ is $\langle A\rangle$, since it acts discretely
by translations on the axis and $A$ is primitive.
If every element moving $o$ by less than $4s_0$
belonged to it, the open ball of radius $2s_0$ about the
image of $o$ in the cylinder $\langle A\rangle\backslash\HH^2$
would inject in $S$. The ball contains the tube of
radius $3s_0/2$ about the core, of area
$2s_0\sinh(3s_0/2)>8\pi$ since $s_0>2$.
This proves the assertion.

Now $A,B$ have no common eigenline: in a discrete
torsion-free cocompact Fuchsian group two hyperbolic elements
sharing a boundary fixed point commute. For the generators
$G,H$, all of
\[
           G,\quad GH^{\pm1},\quad ABG^{\pm1},\quad [A,B]
\]
have translation length less than $4qs_0$, using
$5+2q<4q$ for the third word and $10<4q$ for the last.
The length hypothesis therefore transfers the properties of $Z$
from the triangle group to these words, with $Z=4$ for the
identity.

\paragraph{The quaternion algebra.}
We now apply the same argument to $\Gamma$ and to the original
triangle group. For the triangle group take $A=Y$ and $B=XY$.
They generate projectively, have distinct centers and satisfy
$\tr(AB)=-\sqrt2\alpha$. In both groups the traces of $A,B,AB$
are nonzero.
For any lift $G$ of nonzero trace write $G_*=G/\tr G$.
Then $\det G_*=1/Z(G)$ and
\[
  \tr(G_*H_*)=
  \frac{Z(G)Z(H)+Z(GH)-Z(GH^{-1})}{2Z(G)Z(H)}
\]
by the trace identity. Consequently the span over $K$ of
$1,A_*,B_*,A_*B_*$ is a quaternion algebra $D$ split at
the geometric place. Indeed the four matrices are independent
by the absence of a common eigenline, as seen by diagonalizing
$A$ over $\CC$. Cayley--Hamilton and
\[
       UV+VU=\tr(U)V+\tr(V)U+
             (\tr(UV)-\tr(U)\tr(V))\,1
\]
show closure under multiplication, and extending scalars
gives the full matrix algebra. All $G_*$ for the generators
belong to this algebra by trace pairings with the basis:
for the last pairing apply the formula to $AB,G$ and
multiply by $\tr(A_*B_*)$. The group lies projectively
in $D^\times/K^\times$.

For $k=5$ the algebra ramifies at the other real place.
For the triangle this follows from the unitary model.
For the surface, suppose it split there. The images of
$A_*,B_*$ have positive determinant, and the first is
elliptic. The commutator would have trace at least two.
Indeed a rotation times the inverse of a conjugate
rotation of the same angle has trace
$2+2(\cosh d-1)\sin^2 u$ with $d$ the distance between
centers and $2u$ the angle, taking the conjugate lift.
This follows by conjugating a rotation matrix by
$\operatorname{diag}(e^{d/2},e^{-d/2})$. It contradicts
the strict conjugate bound for $Z([A,B])$.

\paragraph{Local stabilizers and area.}
At a finite place where $D$ splits, every generator and
the product of any two generators fix points on the tree
of homothety classes of local lattices. Indeed $Z$ is
integral, so the two eigenvalues have equal valuation
and the projective powers are bounded. The tree is
understood with edge midpoints. The fixed subtrees of
the generators meet pairwise: isometries fixing disjoint
subtrees have hyperbolic product. The intersection
property for subtrees gives a common vertex or edge
midpoint. Choose a vertex whenever possible, taking a
fixed reference order at almost all places.

Let $P$ be the finite ramification set of $D$, $E$ the
set of required edge places and $q_v$ the residue size.
The positive projective stabilizer $\Lambda$ of these
choices is the normalizer of the corresponding Eichler
order of squarefree level \cite[Section~1]{LV}.
It contains the group under consideration, so its area
is at most $8\pi$. The globally split algebra over $\QQ$
is impossible by cocompactness. By the norm-one area
formula \cite[(1.22)]{LV} we have
\begin{equation}\label{e:area}
        \operatorname{area}(\Lambda)\ge
        c_K\prod_{v\in P}\frac{q_v-1}{2}
              \prod_{v\in E}\frac{q_v+1}{2},
 \qquad
 c_{\QQ}=\frac\pi3,\quad c_{\QQ(\sqrt5)}=\frac\pi{15}.
\end{equation}
For the norm-one subgroup the area formula is exact, with the
factors of two omitted from the denominators. The value of the
second constant follows from $\zeta_{\QQ(\sqrt5)}(-1)=1/30$,
using the quadratic character modulo five and the functional
equation. Both fields have
narrow class number one, by the Minkowski bound and the
signs of $-1,\varphi$ in the quadratic case. The norm
square class is supported on $P\cup E$ since determinants
have even valuation at a fixed vertex, and the totally
positive units are squares. The kernel of the norm class
is the projective norm-one group of the order, since at
an edge a norm-one element fixes both endpoints. This
bounds the index by $2^{|P|+|E|}$.

\paragraph{A finite test for $P$.}
Over the rationals, the only factor in \eqref{e:area} that can be
less than one is $1/2$ at two. Hence $q_v\le97$ for $v\in P$. In
the quadratic case the smallest prime norm is four, giving
$q_v\le241$. To restrict $P$ to $\{2,3\}$ and $\{(2)\}$,
respectively, we use the absolute traces below. Section~6.2
verifies that they occur in both surfaces in the corresponding
row. They are at most eighteen, so the lengths lie below the
stated cutoffs and the same absolute traces occur in $\Gamma$ and
in the triangle group.
\[
\begin{array}{c|c|c}
 k&\text{absolute traces used, in order}
       &\text{numbers of other primes remaining}\\\hline
 5&2\varphi,\ 2+4\varphi,\ 4+4\varphi,\ 2+6\varphi,\
          4+6\varphi,\ 4+8\varphi &27,27,14,7,3,0\\
 6&2\sqrt3,\ 8,\ 10,\ 6\sqrt3,\ 12,\ 8\sqrt3 &12,7,7,2,1,0
\end{array}
\]
For each $Z$ the discriminant square class of the element
is $Z(Z-4)$, by trace normalization. This cannot be a
nonzero square locally at a division place. At $k=5$
we can use just $Z-4$, since each listed trace belongs
to $K$. Discard a prime whenever this chosen test
value is a nonzero square in its residue field, by
Hensel's lemma. To reproduce the counts start with the
$23$ rational primes $5\le p\le97$ or the $52$ odd
prime ideals of $\QQ(\sqrt5)$ of norm at most $241$.
For the latter reduce $\varphi$ at each root of
$X^2-X-1$ modulo $p$, counting a double root once.
If there is no root and $p^2\le241$, use the quadratic
field, where the square test is the ordinary test on
the norm. The second trace at $k=5$ and the third at
$k=6$ are from doubling the systole and exclude no further
prime. These are all the required tests.

Quaternion ramification has even cardinality. Since the split
rational algebra is excluded, $P$ must be exactly $\{2,3\}$ over
$\QQ$ and $\{(2)\}$ over $\QQ(\sqrt5)$. The two algebras in each
comparison are therefore isomorphic over $K$. On extending an isomorphism at the
geometric place we get an automorphism of the real matrix
algebra, hence conjugation by a real invertible matrix by
Skolem--Noether. This is a hyperbolic isometry, possibly
reversing orientation. We can therefore work in the same
embedded algebra.
There is no required edge at any
split place, since all generators have norm class supported
on $P$ by the initial trace test. Here $\tr G_*=1$
and $\det G_*=1/Z(G)$, and a determinant of even
valuation cannot exchange the endpoints of an edge.

All positive maximal-order stabilizers for this algebra are
conjugate. We may choose the local conjugators to be units of one
fixed order almost everywhere. Their norm ideal has a totally
positive generator, and the norms of local units exhaust the
local units. After adjusting by such units and dividing out a
$K$-rational quaternion of the prescribed norm, we obtain a
norm-one adelic conjugator. Strong approximation now gives a
$K$-rational conjugator satisfying the open conditions at the
finite places \cite[Main Theorems~14.7.4, 28.5.3]{Voi}.
Finally \eqref{e:area} gives $\pi/10$ and $\pi/6$
respectively, the actual areas of the triangle groups.
Thus the stabilizer containing $\Delta_k$ equals it.
This proves that $S$ covers the same triangle.

\subsection{The sharp cutoffs on the triangle}

It remains to compare the $30\,756$ and $7\,628$ actions in the
two relevant rows of Table~\ref{tab:three}. For $T=18$,
Lemma~\ref{l:bound} gives the search bound $2T^2-4=644$. An
absolute trace greater than two occurs on the surface precisely
when a word with that trace fixes a sheet. For $k=5$ the six
entries in the preceding table give all absolute traces of $S_0$
in this range. For $k=6$ we also find $14$ and $10\sqrt3$.

For each trace we retain the actions that agree with $S_0$ on its
presence or absence. Conjugacy invariance lets us cancel inverse
end letters and test one word per cyclic class. The last test, at
the endpoint, gives the following counts.
\[
\begin{array}{c|c|cc}
 k&\text{endpoint}&\text{strictly below}&\text{through}\\\hline
 5&4+6\varphi&3&2\\
 6&12&3&2 .
\end{array}
\]
The rooted codes identify the two remaining actions in each row
as $A,B$. The third action differs at the endpoint, so its
surface is isometric to neither. Its zero-based index in the
corresponding binary list is $22914$ for $k=5$ and $5334$ for
$k=6$. At $k=5$ the endpoint
has a geometric interpretation: by \eqref{e:right}
it is the absolute trace of the product of the two
perpendicular witnesses, $2\varphi^4=4+6\varphi$.
This proves Theorem~\ref{t:partners}.
\hfill$\square$

\paragraph{Reproduction.}
The supplement at
\href{https://github.com/Farland-science/sunada-pairs}{\texttt{github.com/Farland-science/sunada-pairs}}
provides the actions and exact checks for the characters and
short geodesics. The code uses Python integers and rationals for
the smaller tables and GMP for the large mass calculations. Each
record in a binary triangle list stores a permutation on $n$
letters in $n$ bytes. The verifier checks transitivity, orders,
rooted codes, automorphism orders, mirror classes and comparison
results independently of the search and its pruning rules.

To generate the triangle lists, one can fix $Y$ and build $X$ one
image at a time. A chain of $X$ or $YX$ must close as soon as it
reaches its prescribed length. By symmetry, one letter suffices
to represent an unused $Y$-cycle. For $(2,2,2,k)$ one can fix the
order-$k$ permutation, choose the last involution and factor the
remaining permutation into two fixed-point-free involutions by
pairing cycles of equal length in reverse order.

\paragraph{Formal verification.}
For the eighty-sheet pair, Lean verifies equality of permutation
characters, both subgroup indices, discreteness, projective
torsion-freeness and nonconjugacy of the stabilizers by real
projective matrices. The geometric interpretation, Sunada's
theorem, the census and the exclusion of a third partner lie
outside the formalization.

\paragraph{AI assistance.}
Generative AI tools assisted with proof exploration, verification code,
and editing. The author is responsible for the paper's entire content.

\smallskip
\noindent{\small Correspondence via
\href{https://farland.science/\#contact}{\texttt{farland.science/\#contact}}.}

\clearpage
\begin{thebibliography}{10}
\bibitem{BK} D.~Barden and H.~Kang,
\href{https://doi.org/10.1017/S0305004112000126}{Isospectral surfaces of
genus two and three}, \emph{Math. Proc. Cambridge Philos. Soc.}
\textbf{153} (2012), 99--110.
\bibitem{Buser} P.~Buser, \emph{Geometry and Spectra of Compact
Riemann Surfaces}, Progress in Mathematics 106, Birkh\"auser, 1992.
\bibitem{DR} P.~G.~Doyle and J.~P.~Rossetti,
\href{https://nyjm.albany.edu/j/2008/14-7.html}{Isospectral
hyperbolic surfaces have matching geodesics}, \emph{New York J.
Math.} \textbf{14} (2008), 193--204.
\bibitem{FL} S.~Fomin and N.~Lulov, \href{https://doi.org/10.1007/BF02355806}
{On the number of rim hook tableaux}, \emph{J. Math. Sci. (New York)}
\textbf{87} (1997), 4118--4123.
\bibitem{Josefsson} K.~Josefsson,
\href{https://hexagonmath.org/2612.13461v1}{Isospectral hyperbolic
surfaces of genus three}, Hexagon 2612.13461v1, December 31, 2026.
\bibitem{LL} E.~A.~Lauret and B.~Linowitz,
\href{https://nyjm.albany.edu/j/2024/30-31v.pdf}{The spectral geometry
of hyperbolic and spherical manifolds: analogies and open problems},
\emph{New York J. Math.} \textbf{30} (2024), 682--721.
\bibitem{LMPT} B.~Linowitz, D.~B.~McReynolds, P.~Pollack and
L.~Thompson, \href{https://arxiv.org/abs/1407.2294v2}{Counting and
effective rigidity in algebra and geometry}, arXiv:1407.2294v2.
\bibitem{LV} B.~Linowitz and J.~Voight,
\href{https://doi.org/10.1007/s00209-015-1500-1}{Small isospectral and
nonisometric orbifolds of dimension 2 and 3}, \emph{Math. Z.}
\textbf{281} (2015), 523--569.
\bibitem{Mac} I.~G.~Macdonald, \emph{Symmetric Functions and
Hall Polynomials}, second edition, Oxford University Press, 1995.
\bibitem{Reid} A.~W.~Reid,
\href{https://doi.org/10.1215/S0012-7094-92-06508-2}{Isospectrality
and commensurability of arithmetic hyperbolic $2$- and $3$-manifolds},
\emph{Duke Math. J.} \textbf{65} (1992), 215--228.
\bibitem{Sun} T.~Sunada, \href{https://doi.org/10.2307/1971195}{Riemannian coverings and isospectral
manifolds}, \emph{Ann. of Math.} (2) \textbf{121} (1985), 169--186.
\bibitem{Heat} D.~V.~Vassilevich,
\href{https://arxiv.org/abs/hep-th/0306138}{Heat kernel expansion:
user's manual}, \emph{Phys. Rep.} \textbf{388} (2003), 279--360.
\bibitem{Voi} J.~Voight, \href{https://jvoight.github.io/quat-book.pdf}
{Quaternion Algebras}, Graduate Texts in Mathematics 288, Springer, 2021.
\end{thebibliography}
\end{document}